\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={D\'aniel Varga},pdftitle={A short proof of Ju's covering theorem on the circle}]{hyperref}
\newcommand{\T}{\mathbb T}
\newcommand{\m}{\mu}
\newtheorem*{theorem}{Theorem}
\newtheorem*{lemma}{Lemma}
\begin{document}
\begingroup
\renewcommand{\thefootnote}{\ensuremath{\ast}}
\begin{center}
{\LARGE\bfseries A short proof of Ju's covering theorem on the circle\par}
\medskip
{\large D\'aniel Varga\footnote{Supported by grant NKFIH-153165 and by the Ministry of
Innovation and Technology \mbox{NRDI Office} within the framework of the
Artificial Intelligence National Laboratory \mbox{(RRF-2.3.1-21-2022-00004)}.}\par}
\smallskip
{\small HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Budapest\par}
\end{center}
\endgroup

\begin{abstract}
Muchen Ju~\cite{Ju} settled a conjecture of Kravitz by proving that the
maximum size of a set $A\subseteq\mathbb F_p$ with $A+A-2A\ne\mathbb F_p$
is $(1/4+o(1))p$ as $p$ tends to infinity through the primes.
Ju's proof relies on a covering theorem on the circle
$\T=\mathbb R/\mathbb Z$. He showed that if $A\subseteq\T$ is a finite union of closed
arcs and has measure greater than $1/4$, then $A+A-2A=\T$.
We give a short proof that extends this conclusion to every Lebesgue
measurable $A\subseteq\T$ of measure greater than $1/4$.
The key idea is to count preimages under a single, suitably chosen
iterate of the doubling map.
\end{abstract}

\noindent
Write $\T=\mathbb R/\mathbb Z$ with normalized Lebesgue measure $\m$.
We use $nA=\{na:a\in A\}$ for dilates and $A+B=\{a+b:a\in A,\ b\in B\}$
for sumsets.

\begin{theorem}[Extension of Ju's covering theorem on the circle]
If $A\subseteq\T$ is measurable and $\m(A)>1/4$, then
\[
                        A+A-2A=\T.
\]
\end{theorem}

\noindent
The bound is sharp. For $A=(0,1/4)$ the sumset is the image of
$(-1/2,1/2)$ and misses $1/2$.

Kravitz asked how large a subset $A$ of a cyclic group of prime order $p$
can be if $A+A-2A$ misses a point. Lev, Matolcsi, Pach and Varga
\cite{LMPV} proved the upper bound $2p/7$ for $p>3$. Ju~\cite{Ju}
settled the asymptotic problem, obtaining $(1/4+o(1))p$ for the maximum.
Ju proved the covering theorem on the circle for finite unions of
closed arcs~\cite[Lemma~2.1]{Ju}.

The extension to measurable sets also follows from Ju's lemma by compactness.
Indeed, take a compact $K\subseteq A$ of measure greater than $1/4$.
Its closed $\varepsilon$-neighbourhoods are finite unions of arcs.
For any fixed target $t$, choose a representing triple in each such
neighbourhood with $\varepsilon=1/j$. A convergent subsequence gives a
representing triple in $K^3$. We give a direct argument below.

\medskip
\noindent
We first recall Raikov's circle inequality \cite[Section~4]{Raikov}.
We use inner measure $\m_*$ to avoid any measurability assumption on
the sumset. The proof uses Dyson's $e$-transform \cite{Dyson} and
averaging over translates (compare \cite[Section~2]{Ruzsa}).

\begin{lemma}[Raikov]
For nonempty measurable $E,F\subseteq\T$,
\[
                 \m_*(E+F)\geq\min\{1,\m(E)+\m(F)\}.
\]
\end{lemma}
\begin{proof}
Put $a=\m(E)$ and $b=\m(F)$. If either is zero, use a translate of
the other set. Otherwise $s\mapsto\m(E\cap(F+s))$ is continuous by
continuity of translations in $L^1$, and its mean is $ab$ by Fubini.
Hence some translate $F'$ of $F$ has $\m(E\cap F')=ab$.
Replace $(E,F)$ by $(E\cup F',E\cap F')$. Since
\[
                 (E\cup F')+(E\cap F')\subseteq E+F',
\]
the inner measure of the sumset cannot increase. The measures change
by $(a,b)\mapsto(a+b-ab,ab)$. Iterating, the first is nondecreasing and the second nonincreasing, with their sum fixed. At the limit
$b_\infty=a_\infty b_\infty$, so $a_\infty=\min\{1,a+b\}$.
At every finite step the second set has positive measure, so the sumset
contains a translate of the first set. Thus the original inner measure
is at least $a_\infty$.
\end{proof}
\newpage
\begin{proof}[Proof of the theorem]
Fix $t\in\T$. We seek $a,b,c\in A$ with $a+b=t+2c$.
If $\m(A)\geq 1/2$, then $\m_*(A+A)=1$ by the lemma, so $A+A$
meets $t+2A$, which has positive measure. Assume henceforth that
$\m(A)<1/2$.

\medskip
\noindent\textit{Choosing the scale.}
For each positive integer $m$, the map $u\mapsto mu$ is a linear
rescaling on each of $m$ half-open arcs of length $1/m$, so it takes
measurable sets to measurable sets. Let $z$ be a density point of $A$
and let $I_m$ be the half-open arc of length $1/m$ centred at $z$.
On this arc the map is one-to-one and multiplies length by $m$. Thus
\[
                 \m(mA)\geq m\,\m(A\cap I_m)\longrightarrow 1.
\]
Taking the first power of two for which the image has measure at least
$1/2$, and writing it as $2n$, we obtain
\[
                    \m(nA)<1/2\leq\m((2n)A).
\]

\noindent\textit{Counting the preimages.}
Let $A_i$ be the set of points $x$ for which at least $i$ of the $n$
solutions of $nu=x$ lie in $A$. Counting these solutions in two ways
gives, for $0\le x<1$,
\[
       \sum_{i=1}^n \mathbf 1_{A_i}(x)
       =\sum_{j=0}^{n-1}\mathbf 1_A\bigl((x+j)/n\bigr).
\]
In particular the level sets $A_i$ are measurable. Integration gives
$\sum_i\m(A_i)=n\m(A)$. Pairing the indices in reverse order, we get
\[
 \frac1n\sum_{i=1}^n\bigl(\m(A_i)+\m(A_{n+1-i})\bigr)=2\m(A)>1/2.
\]
Choose $i$ for which the summand exceeds $1/2$. Each of the two sets
lies in $nA$ and hence has measure less than $1/2$. If either were empty,
the other would have measure greater than $1/2$. Hence the lemma gives
$\m_*(A_i+A_{n+1-i})>1/2$. This sumset must meet $nt+(2n)A$, which has
measure at least $1/2$. Consequently there are
\[
      x\in A_i,\qquad y\in A_{n+1-i},\qquad c\in A
      \qquad\text{with}\qquad x+y=n(t+2c).
\]

\noindent\textit{Lifting the solution.}
Arbitrary preimages $a,b$ of $x,y$ would give only
$a+b=t+2c+k/n$ for some integer $k$. Instead, for each of the $n$
solutions of $na=x$, pair $a$ with the unique point $b=t+2c-a$
giving the desired sum. Then
\[
                     nb=n(t+2c)-na=x+y-x=y.
\]
Distinct $a$'s have distinct partners, so every preimage of $y$ occurs
exactly once. At least $i$ pairs have $a\in A$, while at most $i-1$
have $b\notin A$. Hence some pair lies in $A\times A$, as required.
\end{proof}

\small
\noindent\textbf{Use of AI.}
In a discussion initiated by the author, OpenAI's ChatGPT proposed the
single-scale argument and the direct measurable proof, assisted with the
literature search, and drafted the text.

\end{document}